\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.83in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdfstartview=FitH}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title[Inequality (70) in Ramanujan's Highly Composite Numbers]{Inequality (70) in Ramanujan's\\ \textquotedblleft Highly Composite Numbers\textquotedblright{} Is False}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026\qquad DOI\enspace\href{https://doi.org/10.5281/zenodo.25766335}{10.5281/zenodo.25766335}}
\newcommand{\leanarchive}{The Lean sources and verification logs accompany this paper in a separate ZIP archive.}
\begin{document}

\begin{abstract}
In 1915, Ramanujan published an inequality in his celebrated paper \textit{Highly Composite Numbers} which, already at $N=12$, asserts that $1/2$ exceeds a quantity greater than $31\,262$. We prove that this failure is systematic. Every highly composite number $N\ge12$ admits a counterexample satisfying Ramanujan's stated hypotheses, even with his later choices of $\nu$ and $\lambda$. We prove minimality at $12$ and characterize every failure with nonzero denominator. The error comes from raising a negative lower bound to an even power. Our correction gives a direct proof of (71), for which Ramanujan himself had already removed the temporary hypothesis. Lean~4 verifies both theorems.
\end{abstract}
\maketitle
\section{The inequality and its first failure}
An integer $N\ge1$ is highly composite if its divisor count $d(N)$ exceeds
$d(M)$ for every positive $M<N$. Write $a_p=v_p(N)$, with $a_p=0$ if $p\nmid N$.
In \S14 of his 1915 paper \cite[p.~368]{R}, reprinted in \cite[p.~95]{C}, Ramanujan considers primes $\mu<\lambda$ with $\mu$ at most the largest prime factor of $N$. For an auxiliary prime $\nu$ put
\[
 k=\pi(\mu),\quad t=\frac{\log\lambda}{k},\quad B=t+\log\mu,\quad
 r=\frac{1+a_\lambda}{2+a_\lambda},\quad
 D=\left(\sqrt{(1+a_\nu)\log\nu}-\sqrt{\log(\mu\nu)}\right)^2 .
\]
His temporary hypothesis is
\begin{equation}\label{adm}
 a_p\log p>t\qquad\text{for each prime }p\le\mu.
\end{equation}
Under this hypothesis his inequality (70) reads
\begin{equation*}\tag{R70}\label{R70}
                 r>\left(1-\frac BD\right)^k.
\end{equation*}
Ramanujan's next section uses $\nu=2$ and takes $\lambda$ to be the first prime above the largest prime divisor. Even with these choices the failure is systematic.

\begin{theorem}\label{all}
Let $N\ge12$ be highly composite. Write $P$ for its largest prime factor and $\lambda$ for the next prime. Choose $\mu$ to be the largest prime at most $P$ for which $\pi(\mu)$ is even, and put $\nu=2$. Then \eqref{adm} holds and $0<2D<B$. Thus $r=1/2$ while the right side of \eqref{R70} exceeds $1$.
\end{theorem}

\subhead{Example}
For $N=12$ the primes $(\mu,\lambda,\nu)$ are $(3,5,2)$. The condition reduces to $4>\sqrt5$ and $3>\sqrt5$. Here
\[
  B=\log 3+\tfrac12\log5,\qquad D=(\sqrt{\log8}-\sqrt{\log6})^2.
\]
The right side of \eqref{R70} is approximately $31\,262.86$. The number $12$ has six divisors and every smaller positive integer has at most four.

\subhead{Literature}
Alaoglu and Erd\H{o}s \cite[\S4]{AE} sharpened estimates for the exponents of highly composite numbers. Nicolas \cite{N} discussed a different issue concerning possible ties in \S44. We found no correction of \eqref{R70} there or in Berndt's commentary \cite[pp.~362--364]{B}. We make no claim to priority.

\section{Proof of the uniform counterexample}
\begin{proof}[Proof of Theorem~\ref{all}]
Every prime below $P$ divides $N$, since replacing $P$ by a missing smaller prime would give at least as many divisors at a smaller integer. Write $a=a_2$. If $P>2$ and $2^j<P$, comparison with $N2^j/P$ gives
\[
 (1+a+j)a_P<(1+a)(1+a_P),\qquad j\le a.
\]
Also, whenever $\lambda<2^s$ we have $a+1<2s$. Indeed, if $s\le a$, comparison with $N\lambda/2^s$ gives $2(a+1-s)<a+1$, and otherwise the conclusion is immediate. These comparisons yield
\begin{equation}\label{sand}
 P\le 2^{a+1},\qquad 2^{\lceil a/2\rceil}\le\lambda .
\end{equation}
If $P=2$, taking $s=2$ gives $N\le4$. Thus $P\ge3$. Moreover $a\ge2$. This follows by taking $j=2$ if $P\ge5$. If $P=3$, the comparison with $2N/3$ gives $a_3\le a$, so $a\le1$ would give $N\le6$.

Let $p_i$ denote the $i$th prime, starting with $p_1=2$. Then $\mu=p_k$, $P\in\{p_k,p_{k+1}\}$ and $\lambda\le p_{k+2}$. For $k\ge4$ we have $p_{k+2}<2^k$, by induction from $p_6=13<16$ using Bertrand's postulate. Hence $t<\log2$. For $k=2$ we have $\lambda\le7$ and $2^a\ge4$, so both prime powers exceed $\sqrt\lambda$. This proves \eqref{adm}.

Set $u=\log2$, $M=\log\mu$, $A=(1+a)u$ and $Y=M+u$. Then $u<M$, $A\ge M$ and $A\ne Y$ because $\mu$ is odd. By \eqref{sand} and $\lambda\le4\mu$ we have
\[
 A\le2\log\lambda+u\le2M+5u .
\]
We show that $|\sqrt A-\sqrt Y|<\sqrt{M/2}$. In one direction, $\sqrt Y<\sqrt{2M}<\sqrt A+\sqrt{M/2}$. For the other direction, even $k$ forces $\mu=3$, $\mu=7$ or $\mu\ge13$. We use the following estimates.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$\mu$ & bound on $\lambda$ & bound on $A$ & comparison\\
\midrule
$3$ & $7$ & $5u$ & $5u<2Y$\\
$7$ & $13$ & $7u$ & $7u<2Y$\\
$\ge13$ & $4\mu$ & $2M+5u$ & $11u<3M$\\
\bottomrule
\end{tabular}
\end{center}
In the first two rows $\sqrt A-\sqrt Y<\sqrt Y/2<\sqrt{M/2}$. In the last, $13^3>2^{11}$ and
\[
 9(7M^2-8Mu-64u^2)=(3M-11u)(21M+53u)+7u^2>0 .
\]
Consequently $(M/2+4u)^2<2MY$, so $A\le2M+5u<(\sqrt Y+\sqrt{M/2})^2$. We obtain $0<2D<M<B$. The base in \eqref{R70} is less than $-1$ and $k$ is even.
\end{proof}
\subhead{Why the construction starts at twelve}
Under \eqref{adm}, even $k$ implies $\mu\ge3$ and $6\mid N$. If $N<12$, this forces $N=6$. Since $\mu$ is a prime divisor of $N$, we must have $\mu=3$. But then $\lambda\ge5$ and the condition at $2$ would require $2>\sqrt{\lambda}$. The failure criterion below rules out odd $k$ when $D>0$.

\subhead{Scope of the correction}
Ramanujan himself drops \eqref{adm} for (71). Immediately after that display he treats the complementary case by means of $(67')$ and (72) \cite[p.~95]{C}. The error concerns the intermediate step \eqref{R70}. We give a single proof of (71) that avoids this step.

Our choice of $\mu$ differs from Ramanujan's in his final estimate for $a_2$. For (83) he takes $\mu$ of order $\sqrt{\log P\,\log\log P}$ \cite[p.~97]{C}. In that range \eqref{R70} holds for sufficiently large $P$. Indeed, $\log\mu=o(\log P)$ and $\pi(\mu)\to\infty$, so $B=o(\log P)$ by $\lambda<2P$. But $(1+a_2)\log2\ge\log P$ by \eqref{sand}, so $D\ge(\sqrt{\log P}-\sqrt{\log(2\mu)})^2>B$ eventually. Theorem~\ref{fix} then gives \eqref{R70}.

A zero denominator is a separate issue. At $N=12$, keeping $\mu=3$ and $\lambda=5$ but taking $\nu=3$ gives $a_3=1$ and $D=(\sqrt{2\log3}-\sqrt{\log9})^2=0$. In this case \eqref{R70} is undefined, whereas (71) remains meaningful.

\newpage
\section{Repair and exact failure criterion}
Write $z_+=\max(0,z)$. The next result does not require \eqref{adm}.
\begin{theorem}\label{fix}
Let $N$ be highly composite and $\mu,\lambda,\nu$ primes with $\mu<\lambda$. For $D>0$ one has
\begin{equation}\label{repair}
                  (1-B/D)_+^k<r.
\end{equation}
Consequently, if $c=r^{1/k}$, then for all $D\ge0$
\begin{equation*}\tag{R71}\label{R71}
       D(1-c)<B .
\end{equation*}
For $D>0$, \eqref{R70} fails exactly when $k$ is even and $D\le B/(1+c)$.
\end{theorem}

\begin{proof}
We first establish the comparison used in Ramanujan's $(67')$. For any prime $p\le\mu$ set $u=\log\nu$, $v=\log p$, $w=\log\mu$, $X=a_\nu u$, $Y=a_pv$. We claim
\begin{equation}\label{rad}
 D<Y+w .
\end{equation}
If $X>Y$, let $s=(X-Y)/2$, $j=\lfloor s/v\rfloor$ and $b=1+\lfloor s/u\rfloor$. The primes are distinct and $jv\le s<bu$. Since $a_\nu\ge1$ and $s/u\le a_\nu/2<a_\nu$, we have $b\le a_\nu$. Hence $Np^j/\nu^b$ is a smaller positive integer. Comparing divisor counts and using $j+1>s/v$, $b\le1+s/u$ gives
\[
 (Y+s)(X-s)<(Y+v)(X+u).
\]
Expansion gives $(X-Y+2u)^2<4(X+u)(v+u)$. Thus $X-Y+2u<2\sqrt{(X+u)(w+u)}$. For $X\le Y$ the last inequality follows directly from $w>0$. Expanding $D$ proves \eqref{rad} in either case.

If $D\le B$, \eqref{repair} is immediate whenever defined. Otherwise \eqref{rad} implies $Y>t$ for every $p\le\mu$. Put $b_p=1+\lfloor t/\log p\rfloor$. We have $b_p\le a_p$ and $\sum_{p\le\mu} b_p\log p>kt=\log\lambda$, the sums and products being over primes. Comparison with $N\lambda/\prod_{p\le\mu}p^{b_p}$ now gives
\[
 r>\prod_{p\le\mu}\left(1-\frac{b_p}{1+a_p}\right),\qquad
 \frac{b_p}{1+a_p}\le\frac{t+v}{Y+v}
 \le\frac{t+w}{Y+w}<\frac BD .
\]
The middle comparison uses $(w-v)(Y-t)\ge0$. Since $1-B/D>0$ in this case, multiplication proves \eqref{repair}. Without the sign check it would be invalid to multiply the common lower bounds.

Taking the positive $k$th root gives \eqref{R71}, which is also immediate at $D=0$. For $D>0$ the only remaining possibility for failure of \eqref{R70} is a negative base with even exponent. Its magnitude must be at least $c$, exactly the condition stated.
\end{proof}

\subhead{Formal verification}
Lean 4.28.0 and Mathlib check both theorems, the choice of primes, the threshold and the example at $12$. The formal example proves that the right side exceeds $1$. The decimal value is a numerical illustration. \leanarchive\par
\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. OpenAI's ChatGPT assisted with the mathematical arguments, literature search, computations, Lean formalization and drafting. The author directed the research, determined its scope and is responsible for the final review and approval of the manuscript.\par}
\begingroup
\setlength{\parskip}{0pt}

\endgroup
\end{document}